\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\lc}{\operatorname{lc}}
\date{29 December 2026}
\author{Pengcheng Chen}
\title{The degree spectrum of primitive values after polynomial substitution}
\begin{document}
\maketitle
\begin{abstract}
Let a monic irreducible binary form of degree at least three over
$\mathbb C[S]$ split into Laurent factors at infinity. Substitute
$S=P(T)$ of degree $m\ge2$ and take coprime polynomial pairs outside
$\mathbb C[P]^2$. We determine all degrees of the resulting values
by describing the simultaneous degrees of the individual factors.
The answer depends on $P$ only through $m$. At fixed value degree
the distinct vectors of factor degrees index the irreducible
components of the reduced locus. Each component is open in an
explicit linear space. For a fixed form the degrees of root
differences and finite lists of convergent denominator degrees
determine the numerical spectrum for every $m$. The conductor and
the number of gaps are eventually affine on residue classes of $m$.
The same holds for the number of components along each fixed
integral affine function of $m$, although this may require longer
lists. Two cubics illustrate the distinction at degree $5m+1$.
\end{abstract}



\section{The question and the answer}
What degrees can a polynomial Thue form represent after a change
of parameter? We require the coordinates to be coprime and exclude
pairs that already come from the parameter ring. For instance,
for the quartic of Fuchs and Jadrijevi\'c, substitution of any
polynomial of degree $m\ge3$ gives the first two degrees $m+3,m+4$,
misses $m+5$ and gives every larger degree
(Example~\ref{quartic}). The coefficients of the substitution have
no effect on this list.

For comparison, Ziegler \cite[Theorem~1]{Z} treats a split cubic
with nonzero constant right-hand side and two polynomial parameters.
For split forms with one centre zero and strictly increasing positive
degrees of the other centres, Chen's preprint \cite[Theorem~1.1]{Chen} also
addresses constant right-hand sides.
Fuchs, Jurasi\'c and Paulin
\cite[Theorem~1.1 and the paragraph following it]{FJP} explicitly
observe descent to the parameter ring for a quartic family.
For a different quartic, Fuchs and Jadrijevi\'c
\cite[Theorem~1]{FJ} classify nonconstant pairs with right-hand
side of degree at most the parameter degree. Our question concerns
all degrees, allowing the right-hand side to vary within each degree.

The essential step in Theorem~\ref{spectrum} is to realize a
prescribed denominator degree and exact errors at \emph{all}
Laurent roots simultaneously. Negative degrees of root differences
are allowed. Section~\ref{hankel} separates four issues for a single
root, from a nonzero Hankel kernel to a coprime pair of full
denominator degree outside the parameter ring.
Theorem~\ref{components} gives the components at a fixed value degree.
Theorem~\ref{tail} and Corollary~\ref{windows} distinguish the
finite data sufficient for numerical membership from the data
needed to count components in a specified range.

\paragraph{Related work.}
The linear avoidance argument for exact orders has an analogue
for generalized Weierstrass semigroups
\cite[Proposition~2.1(1), preprint version]{MW}.
For fixed hyperplane arrangements Budur and Tran Quang Tue
\cite[Theorem~1.1(i)--(ii), preprint version]{BT}
decompose contact loci by the orders of the factors.
Here one must also impose the polynomial coordinate bounds,
primitivity and the exclusion of the parameter ring. We give
the nonemptiness and dimension tests in this restricted space.

\paragraph{Relation to companion work.}
The numerical rule, the tail interval and the construction
by polynomial division are recorded in the first of the working
notes \cite{Notes}. The second treats the splitting of truncated
kernels by substitution. We use these constructions to describe
the parameter spaces. Related manuscripts
treat small values and minimizing families \cite{Low,Min}.
The prescribed-vector test in \cite{PB} includes the binary case
and allows further powers of a generator. The comparisons of
different numbers of coordinates in \cite{Chains,Stable} and
the variation of component counts across families in \cite{Late}
are separate questions. All arguments used here are given below.

\subsection*{Notation and main theorem}
Let $F(S;X,Y)\in\C[S][X,Y]$ be homogeneous of degree $d\ge3$,
with $F(S;1,0)=1$ and $F(S;z,1)$ irreducible over $\C(S)$.
Assume its roots $\beta_1,\ldots,\beta_d$ lie in $\C((S^{-1}))$.
They are distinct and irrational. Write $B=\C[T]$, $R=\C[P]\subset B$
for any polynomial $P\in B$ of degree $m\ge2$, and $\alpha_i=\beta_i(P)$.
Use highest Laurent degree with $\deg 0=-\infty$.
Substitution multiplies degrees by $m$ and commutes with taking the
polynomial part $[\,\cdot\,]_+$. We study
\[
 \mathcal D_m=\{\deg F(P;X,Y):(X,Y)\in B^2\setminus R^2,\
                                  \gcd(X,Y)=1\}.
\]
Call such pairs new and primitive. Thus at least one coordinate is outside $R$.
Every such pair has $Y\ne0$ since a primitive pair with $Y=0$
is constant. We keep ordered pairs without dividing by scalars.
The value is the product of the $X-\alpha_iY$, equivalently a
norm in the base-changed finite algebra. Write $n$ for its degree.
We impose no irreducibility hypothesis after substitution.
Call $r$ a nearest branch if $\deg(X-\alpha_r Y)$ is minimal.
Ties are allowed.

Put $w_{ir}=\deg_S(\beta_i-\beta_r)$, $w_{rr}=-\infty$,
$s_r=\sum_{i\ne r}w_{ir}$ and $D=\max_{i\ne r}w_{ir}$ over all
distinct pairs. For each $r$, $\max_i w_{ir}=D$ by the ultrametric
inequality. In fact $D>0$. Otherwise subtracting the polynomial mean
of the roots leaves bounded roots, so the translated monic polynomial
has constant coefficients, contradicting irreducibility.

For the polynomial-part continued fraction of $\beta_r$ let
$\ell_j=\deg_S q_j$ be the denominator degrees,
$0=\ell_0<\ell_1<\cdots$, and $W_j=m\ell_j$, suppressing $r$.
Set
\[
 u_i(r,L,e)=\max\{e,L+mw_{ir}\},\qquad \Phi_r(L,e)=\sum_i u_i(r,L,e).
\]
\begin{theorem}\label{spectrum}
Use integral labels $(r,L,e)$, with $1\le r\le d$, from the following two lists.
\begin{enumerate}
\item $L,e\ge0$ and $(L,e)\ne(0,0)$.
\item For some $j\ge1$,
\[
 W_j\le L<W_{j+1},\qquad -W_j\le e\le-1,\qquad
                         (L,e)\ne(W_j,-W_j).
\]
\end{enumerate}
Then $\mathcal D_m$ is exactly the union of the values $\Phi_r(L,e)$.
More precisely the possible data
$(\deg Y,(\deg(X-\alpha_iY))_{i=1}^d)$ are exactly
$(L,(u_i(r,L,e))_i)$. Each such stratum is a nonempty Zariski open
subset of a linear space of dimension $L+e+2$. The lists of data
depend on $P$ only through $m$.
\end{theorem}

\section{Coordinates and realization}
\begin{proof}[Proof of Theorem~\ref{spectrum}]
We recall the calculation in
\cite[\S1, (1.4)--(1.5) and (1.11)--(1.12)]{S}. Start with
$\gamma_0=\beta_r$, $a_j=[\gamma_j]_+$,
$\gamma_{j+1}=1/(\gamma_j-a_j)$. Use columns
$v_{-1}=(1,0)^t$, $v_0=(a_0,1)^t$,
$v_j=a_jv_{j-1}+v_{j-2}=(p_j,q_j)^t$ for $j\ge1$,
writing $v_0=(p_0,q_0)^t$ too.
Irrationality gives an infinite expansion. Positive degrees of $a_j$
for $j>0$ give $\ell_j=\sum_{k=1}^j\deg a_k$.
Consecutive determinants alternate between $1$ and $-1$.
Substitution in the identity
$\beta_r=(\gamma_{j+1}p_j+p_{j-1})/(\gamma_{j+1}q_j+q_{j-1})$
gives, for $V_j=(p'_j,q'_j)^t=v_j(P)$,
\[
 \deg E(V_j)=-W_{j+1},\quad E(X,Y)=X-\alpha_rY,\quad
 \deg E(V_{-1})=0.
\]
Indeed the determinant is a unit and the original denominator has
degree $\ell_{j+1}$. All steps commute with substitution, so the
infinite expansion excludes rational $\alpha_r$ by polynomial division.

For a new primitive pair choose $r$ minimizing the residual degree
$e=\deg E(X,Y)$, and let $L=\deg Y$. The identity
\[
 X-\alpha_iY=E(X,Y)+(\alpha_r-\alpha_i)Y
\]
gives exactly $u_i(r,L,e)$. At equal summand degrees cancellation
would contradict the choice of $r$. Conversely, once $L,e$ are exact,
it suffices to avoid cancellation at the finitely many equalities
$L+mw_{ir}=e$ with $i\ne r$.

Consider the linear space
\[
 \mathcal V_r(L,e)=\{(X,Y)\in B^2:\deg Y\le L,\ \deg E(X,Y)\le e\}.
\]
Write $B_h$ for polynomials of degree at most $h$.
If $e\ge0$, linear coordinates on this space are
$(Y,H)\in B_L\times B_e$, with $X=[\alpha_rY]_++H$.
The origin of the degree grid gives only old pairs. Otherwise take
$Y$ of exact degree $L$ outside $R$ if $L>0$. Such a choice exists
because $T\notin R$ and the exact degree condition is open. If $L=0$
take $Y=1$ and require $H\notin R$, possible since $e>0$.
Exclude the zero leading coefficient of $H$, finitely many other
leading coefficients at ties, and one value of $H(z)$ at each zero
$z$ of $Y$ to ensure primitivity. Each exclusion removes a proper
affine subspace, even for constant $H$ when that case occurs.
The complement is nonempty since finitely many proper affine
subspaces cannot cover an affine space over $\C$. When $L=0$ the
choice $H\notin R$ suffices because $[\alpha_r]_+\in R$.

Now let $e<0$ and choose $j$ by $W_j\le L<W_{j+1}$. Write uniquely
\[
 (X,Y)^t=A V_j+K V_{j-1}.
\]
The matrix and its inverse are over $R$ since the determinant
is a nonzero constant. Consequently the ideal of
the coordinates is $(A,K)$ and descent is equivalent to $A,K\in R$.
If $K=0$, primitivity forces a scalar multiple of an old column.
Otherwise
\[
 \pm K=E(V_j)Y-q'_j E(X,Y).
\]
The first term has degree $L-W_{j+1}<0$. As the left side is
a nonzero polynomial, the second term has nonnegative degree. Thus
$\deg K=W_j+e\ge0$, excluding $j=0$. At the deleted corner $K$
is constant and the equation for $Y$ makes $A$ constant as well.

For the converse put $a=L-W_j$, $b=W_j+e$. We have $0\le b<W_j$
and $0\le a<W_{j+1}-W_j$. Directly prescribing the degree of
$A$ would ignore cancellation in the denominator. Define
\[
 Q(K)=\left[\frac{K q'_{j-1}}{q'_j}\right]_+,\quad
 A=C-Q(K),\quad
 Y=Cq'_j+(Kq'_{j-1}\bmod q'_j).
\]
These formulas give a linear isomorphism
$B_a\times B_b\longrightarrow\mathcal V_r(L,e)$ in coordinates
$(C,K)$. Indeed $\deg Q(K)\le b-1$ and the two error terms
other than $K E(V_{j-1})$ have bounds
\[
 a-W_{j+1}<-W_j\le e,\qquad b-1-W_{j+1}<b-W_j=e.
\]
The determinant identity bounds $\deg K\le b$ for every point of
the space, and dividing $Y$ by $q'_j$ recovers $C$ of degree at most
$a$. Exact degrees $a,b$ give exact $L,e$. The leading coefficients
of $Y,E$ are then $\lc(C)\lc(q'_j)$ and $\lc(K)\lc(E(V_{j-1}))$.
In particular the expression to keep nonzero at a tie with $i$ is
\[
 \lc(K)\lc(E(V_{j-1}))+
 \lc(\alpha_r-\alpha_i)\lc(C)\lc(q'_j).
\]

If $b>0$, fix $K$ of degree $b$ outside $R$. Avoid
$C(z)=Q(K)(z)$ at every zero of $K$, as well as zero and the
finitely many forbidden values of $\lc(C)$ from ties. These are
proper affine exclusions on $B_a$, including when $a=0$. If $b=0$,
take $K$ a nonzero constant. Then $Q=0$ and $a>0$ by the deleted
corner. Choose $C$ outside $R$ with the same leading coefficient
exclusions. This proves simultaneous realization.

In both charts the exact degrees and noncancellations are open
conditions, and descent cuts out a linear subspace. On $\deg Y=L>0$
coprimality is open by the determinant of multiplication by $X$ on
$B/(Y)$ in the power basis, regular after inverting $\lc(Y)$.
For nonzero constant $Y$ it is automatic. The dimensions in the
two charts coincide since $a+b=L+e$.
\end{proof}

\section{What a truncated Hankel matrix detects}\label{hankel}

Fix a branch $r$ and write $\beta=\beta_r$, $\alpha=\beta(P)$.
For $L\ge0$ and $e\in\Z$ let
\[
 \mathcal K_\alpha(L,e)=
 \ker\big([T^{-u-v}]\alpha\big)_{1\le u<-e,\,0\le v\le L}.
\]
Here $[T^k]$ extracts the coefficient of $T^k$.
Use the coefficients of $Y$ in ascending order. With $X=[\alpha Y]_+$,
the kernel condition is exactly $\deg(X-\alpha Y)\le e$, including
the empty matrix when $e\ge-1$. The analogous notation downstairs
uses $S$. Adding any polynomial $J(T)$ to $\alpha$ leaves this
filtration unchanged. It replaces $X$ by $X+JY$ and preserves
primitivity. In that convention test descent after subtracting
$JY$ from the numerator. In either convention it is equivalent
to $Y\in R$, since $[\alpha\,Y_0(P)]_+=[\beta Y_0]_+(P)$.

Classical rectangular Hankel kernel descriptions include
\cite[Theorem~2.1 and Corollary~2.2]{He}.
The decomposition below uses the maximum rule for errors in
Robertson \cite[Section~2, (2.0.8)--(2.0.11) and the ensuing argument]{Ro}.
In our setting distinct residues suffice for that step even if
$P$ is reducible.
The shifted convergent basis and the ordering of its errors appear
in Hofer \cite[Definition 4 and Lemma 4]{Ho}. We include the short
arguments to specify the rectangular truncations and to relate
the arithmetic restrictions to Theorem~\ref{spectrum}.

\begin{proposition}\label{blocks}
For $0\le h\le\min(m-1,L)$ put
$L_h=\lfloor(L-h)/m\rfloor$ and $e_h=\lfloor(e-h)/m\rfloor$. Then
\[
 \mathcal K_\alpha(L,e)=
 \bigoplus_h T^h\{Y_h(P):Y_h\in\mathcal K_\beta(L_h,e_h)\}.
\]
A basis consists of $T^t q'_k$ with
\[
 0\le t<W_{k+1}-W_k,\qquad W_k+t\le L,\qquad t-W_{k+1}\le e,
 \qquad k\ge0.
\]
\end{proposition}
\begin{proof}
The $T^hP^i$ for $0\le h<m$ and $i\ge0$ have each nonnegative
degree once. In the resulting expansion of $Y$ the errors of the
nonzero summands are $T^h([\beta Y_h]_+-\beta Y_h)(P)$.
Their degrees are at most $h-m<0$ and are distinct modulo $m$.
Thus their maximum is the degree of the sum. This proves the
decomposition. For the basis, omit the error constraint first.
The proposed vectors have all degrees from zero through $L$ exactly
once, and their errors have degrees $t-W_{k+1}$ lying without
repetition in the disjoint intervals $[-W_{k+1},-W_k-1]$.
Consequently imposing the error constraint just selects the stated
vectors. Here the numerator paired with $T^tq'_k$ is exactly
$T^tp'_k$ since its error has negative degree.
\end{proof}

In particular the leading square matrix of order $N>0$ is
nonsingular precisely when $N=W_k$ for some $k>0$.
Indeed its kernel is $\mathcal K_\alpha(N-1,-N-1)$, and for
$W_j\le N-1<W_{j+1}$ the best nonzero error degree is
$-W_{j+1}$. This recovers the classical normal indices, cf.\
\cite[Corollary~1, preprint version]{Bad} applied to
$x^{-1}(\alpha-[\alpha]_+)(1/x)$.

\begin{corollary}\label{thresholds}
Fix $X=[\alpha Y]_+$ at every level, including $e\ge0$.
For $W_j\le L<W_{j+1}$ put $a=L-W_j$. As $e$ increases, the first
kernel containing a denominator of the indicated type occurs at
\[
\begin{array}{ll}
\text{nonzero} & -W_{j+1}\\
\text{degree }L & -W_{j+1}+a\\
\text{primitive of degree }L &
 \begin{cases}-W_{j+1}&a=0,\\-W_j&a>0,\ j>0,\\
 +\infty&a>0,\ j=0,\end{cases}\\[4pt]
\text{new and primitive of degree }L &
 \begin{cases}-W_j+\mathbf 1_{a=0}&j>0,\\
 +\infty&j=0.\end{cases}
\end{array}
\]
The entries are bounds $e$, with $+\infty$ denoting impossibility.
The first two rows test degree conditions alone. In the other two
rows primitivity refers to the pair with the fixed numerator. For the last row every
integer from its finite threshold through $-1$ occurs as an exact
error degree, even with $r$ required to be a nearest branch.
For each such $e$ the kernel has dimension $L+e+2$. An open dense
subset has full degree, is new and primitive and realizes the entire
vector $u(r,L,e)$.
\end{corollary}
\begin{proof}
The first nonzero kernel is $\C q'_j$. At the first bound admitting
degree $L$ the kernel is
\[
 \operatorname{span}_{\C}\{T^t q'_j:0\le t\le a\}.
\]
Indeed $-W_{j+1}+a<-W_j$ excludes earlier blocks and the degree
bound excludes later ones. The dimension is $a+1$, and full degree
requires a nonzero coefficient of $T^a q'_j$.
For $e<-W_j$ only polynomial multiples of $V_j$ occur as pairs,
and for $j=0$ this holds at every level. A multiple is primitive
exactly for a nonzero constant multiplier. If $a>0$ and $j>0$,
the pair $T^a V_j+V_{j-1}$ is primitive of degree $L$ in the
denominator, with error degree $-W_j$. This proves the third row.
For the last row the calculation with $K$ in the negative chart
applies to any branch, independently of nearestness. It excludes
earlier entry and the deleted corner. In particular, if $a=0$
and $j>0$, at $e=-W_j$ the kernel is spanned by
$q'_j,q'_{j-1}$, both in $R$. At $1-W_j$ it also contains
$Tq'_{j-1}$, since $W_j-W_{j-1}\ge2$. The converse and the
dimension assertion follow from the same chart, since projection
onto $Y$ identifies $\mathcal V_r(L,e)$ with the kernel when
$e<0$. In particular the remaining equality conditions can be
imposed simultaneously on that kernel.
\end{proof}

Let $\tau_\beta(l)$ be the first bound with a nonzero kernel
downstairs, and define $\tau_\alpha$ similarly. By
Proposition~\ref{blocks},
$\tau_\alpha(L)=m\tau_\beta(\lfloor L/m\rfloor)$.
At this bound every nonzero denominator belongs to $R$ and is
primitive with its fixed numerator. It has full degree exactly when
$L=W_j$, which implies $m\mid L$. Primitivity is preserved and
reflected by substitution of a B\'ezout identity or a common factor.
For $L>0$ the first bound admitting a denominator outside $R$,
without requiring full degree or primitivity, is
$1+m\tau_\beta(\lfloor(L-1)/m\rfloor)$. Indeed some block with
$h>0$ must occur, and replacing $T^h$ by $T$ strictly improves
the error for $h>1$.

\paragraph{Relation to rational interpolation.}
At fixed $L$ and $e<0$, the third row has an equivalent
one-point Hermite interpolation problem. Put $J=[\alpha]_+$,
$\theta(x)=(\alpha-J)(1/x)$ and
\[
 V(x)=x^L Y(1/x),\qquad U(x)=x^L(X-JY)(1/x).
\]
We have $\deg(X-JY)<L$. Full degree means $V(0)\ne0$, and the
error bound means $V\theta-U\equiv0\bmod x^{L-e}$. Common roots
away from zero correspond by inversion. A common root at $T=0$
is equivalent to $\max(\deg U,\deg V)<L$. Thus up to common
scaling we seek a reduced rational interpolant $U/V$ with this
jet and maximum degree exactly $L$. Conversely these conditions
force $U(0)=0$ and reversal recovers the prescribed numerator.
Rational interpolation with multiple nodes goes back at least to
Antoulas and Anderson \cite{AA}. For the degree
$\delta=\max(\deg U,\deg V)$ of a reduced interpolant, see
Cortadellas Ben\'itez, D'Andrea and Montoro
\cite[Theorems~3.7 and 3.10, Corollary~3.8]{CDM}.
Thus the third row tests a classical degree problem for a varying
jet length. The fourth also removes a linear subspace of
denominators. Simultaneous exact errors use the avoidance argument
of Theorem~\ref{spectrum}.

\paragraph{Row counts and norm degrees.}
Put $H=(d-1)L+ms_r$ and use the shifted level $\lambda=H+e$.
The actual row count is $\max(0,-e-1)$. For a full-degree pair
of exact error $e<0$ with $r$ among its nearest branches we have
\begin{equation}\label{conversion}
 n=\lambda+\sum_{i\ne r}(e-L-mw_{ir})_+,\qquad x_+=\max(x,0).
\end{equation}
This is the sum in Theorem~\ref{spectrum} with the baseline
$e+\sum_{i\ne r}(L+mw_{ir})$ separated out. Fix $r,L$ with
$W_j\le L<W_{j+1}$. Among new primitive pairs with $\deg Y=L$,
negative error at $r$ and $r$ a nearest branch, the minimum for
$j>0$ is $\Phi_r(L,-W_j+\mathbf1_{L=W_j})$. This threshold is
attained with nearestness and the expression increases strictly in $e$.
For $j=0$ there are no such pairs. With all $w_{ir}\ge0$ for $i\ne r$
one has $n=\lambda$. In that case, even for a nonzero vector
in the kernel of lower denominator degree, all other residuals
have degrees at most $L+mw_{ir}$, so the norm degree is at most
$\lambda$. No negative $\lambda$ can admit a nonzero vector. With signed distances the correction in
\eqref{conversion} can be positive. In Example~\ref{tie} with
$L=6$, $m=2$, $e=-4$ and $r=+$ it is zero at the tie. With
the same $L$ and $e=-3$ it is one, so the generic norm degree
is eight although $\lambda=7$.

For the small root of $z^3-S^2z+1=0$, one has $s_r=2$ and
$1/\beta=S^2-\beta^2$, so $\ell_1=2$, $\ell_2=6$.
Take $P=2T^2+3T$ and $L=5$. Here $H=14$, $W_1=4$, $W_2=12$.
The first nonzero vector enters at $\lambda=2$ with denominator $P^2$,
full degree at $\lambda=3$ with $TP^2$, and full primitive degree at
$\lambda=10$ with $TP^2+1$ and numerator $T$. The last vector is new.
The shifted level throughout ranges over all integers. If one
starts at $\lambda=0$ and only deletes rows, each finite first level
is replaced by its maximum with zero. In particular, for the
same root and substitution but $L=1$, the first nonzero kernel
occurs at $e=-4$, whereas $T$ first enters at $e=-3$.
Here $j=0$ and neither level gives a primitive pair of full degree.

\begin{example}[Why nearestness matters]\label{nearest}
In the examples we lift simple roots of polynomial equations at a
formal parameter value zero. At each successive order the unknown
coefficient enters linearly with multiplier the nonzero derivative at
the initial root. Consider the monic form
\[
 F(S;X,Y)=X^3+Y(Y-S^2X)\bigl(X+S(Y-S^2X)\bigr).
\]
For $\beta=1/(S^2+z)$, putting $x=S^{-1}$ and $u=Sz$ gives
$x+(1+x^3u)u(1+u)=0$. Lifting the simple roots $0,-1$ at $x=0$
gives $z_r=-S^{-2}+O(S^{-3})$ and $z_i=-S^{-1}+O(S^{-2})$.
Thus $\deg\beta_r=\deg\beta_i=-2$ and $w_{ir}=-5$.
The product of the roots is $-S$, so the third Laurent root
has degree five. A rational root would be a polynomial dividing
$S$, impossible by these degrees. Since $1/\beta_r=S^2+z_r$,
we have $\ell_1=2,\ell_2=4$ at $r$.

Take $P=T^2$, $L=6$. At $r$ the last row of Corollary~\ref{thresholds}
gives $-4$. Among pairs with negative error at $r$ and $r$
nearest, the minimizing vector is $(-4,-4,16)$ of sum eight. Put
$X=-P+T$ and $Y=P^2X+1$. This is a new primitive pair. For $k=r,i$,
\[
 X-\beta_k(P)Y=\frac{Xz_k(P)-1}{P^2+z_k(P)} .
\]
The numerator has degree zero for $r$ and degree $-1$ for $i$,
with leading term $-T/P$ in the latter case. The vector is
$(-4,-5,16)$, and indeed $F(P;X,Y)=X^3+TY$ has degree seven.
Here $r$ is no longer nearest. Taking $X=-2P+T$ instead and
again $Y=P^2X+1$ realizes $(-4,-4,16)$. In both cases $Y-P^2X=1$
certifies coprimality and the odd term of $X$ certifies newness.
\end{example}

\section{The geometry at fixed degree}
A label determines the set $I=\{i:L+mw_{ir}\le e\}$ of nearest
branches. Both strict inequality and equality are included. The
strata of Theorem~\ref{spectrum} coincide exactly when $(L,e,I)$
agrees. Indeed any $r'\in I$ can be used in the necessity argument
for the same point and recovers its whole vector. Distinct data
give disjoint strata.

\begin{theorem}\label{components}
Fix $P$ and $n\in\mathcal D_m$. The space $S_n$ of new primitive
pairs of value degree $n$, with its reduced coefficient variety
structure, is a finite disjoint union of smooth irreducible components.
They are indexed by the distinct vectors $u$ in
Theorem~\ref{spectrum} of sum $n$. For $e=\min_i u_i$, $M=\max_i u_i$,
the component is open in a linear space of dimension
\[
                         M-mD+e+2.
\]
If $M>e$ it has constant $Y$-degree. If $M=e$ it contains every
$Y$-degree from $0$ to $e-mD$.
\end{theorem}
\begin{proof}
All labels have $L+e\ge1$. Therefore
\begin{equation}\label{bound}
 de\le n,\qquad n\ge(d-1)L+ms_r+e\ge(d-2)L+ms_r+1 .
\end{equation}
These bounds give finitely many labels and bound
$\deg X\le\max(e,L+\deg\alpha_r)$, so we can work in one finite
coefficient space. For a given vector choose $r$ with $u_r=e$.
Then $M=\max(e,L+mD)$. Write $h=M-mD$. If $M>e$, $h=L$.
If $M=e$, $e\ge mD$ and all $0\le L\le h$ give the same vector.

The fiber of $u$ is precisely $S_n\cap\mathcal V_r(h,e)$.
Indeed all residual degrees on this linear space are bounded above
coordinatewise by $u$, so equality of sums forces equality throughout.
The fiber is thus relatively closed.
It is also open in $\mathcal V_r(h,e)$. Require a nonzero
coefficient in each target degree and remove the closed linear
subspace of old pairs. When $M>e$, subtracting a residual of
degree $M$ from one of degree $e$ forces $\deg Y=h$, so the
coprimality test in Section~2 applies. When $M=e$, the polynomial
$X-[\alpha_r]_+Y$ has fixed degree $e$, since
$\deg((\alpha_r-[\alpha_r]_+)Y)\le h-1<e$. It has the same common
factors with $Y$ as $X$ does. Test coprimality by multiplication
by $Y$ modulo this fixed-degree polynomial. This argument also
excludes $Y=0$, since $e\ge mD>0$ in this case.

By Theorem~\ref{spectrum}, with $L=h$, the linear space has
dimension $h+e+2$ and the open set is nonempty. As there are
finitely many fibers, each is also relatively open in $S_n$.
They are smooth and irreducible and hence are the components.
All degree bounds here impose finitely many linear conditions
in the ambient coefficient space. In particular the fibers are
open in their linear closures, and each closure meets $S_n$
only in the corresponding fiber. This also gives a locally
closed realization of $S_n$ with its reduced structure.
\end{proof}

To compare with \cite{BT}, put $t=T^{-1}$, and choose a common
upper bound $c$ for the residual degrees on the bounded ambient
space. Taking the jets of $t^c(X-\alpha_iY)$ through order
$dc-n$ is a linear map. The fiber condition pulls back orders
$c-u_i$ along the coordinate hyperplanes, of total order $dc-n$.
The open and closed decomposition is compatible with this pullback.
Nonemptiness after the arithmetic exclusions and the dimension of
each inverse image require the preceding calculation.

\begin{example}[The reduction is essential]
Take $F=X^3-S^2XY^2+Y^3$, $P=T^2$, $n=6$ and work with
$\deg X\le3$, $\deg Y\le1$. The simple limiting roots of $u^3-u+S^{-3}=0$ after setting
$z=Su$ give three Laurent branches. A rational root would be a
nonzero constant dividing $1$, which is impossible. At the new primitive pair
$(X,Y)=(2T^2+T,1)$ all three residual degrees are two.
Near this point their degree-two coefficients stay nonzero. On
the locus of value degree six this forces every degree to equal
two. Thus $Y$ is constant and $\deg X\le2$ there, and the reduced
locus is open in this four-dimensional linear space.
For the raw equations equating coefficients above degree six to
zero, consider the variation $(4T^3,11T)$. The coefficient of
degree seven in
\[
 (3X^2-T^4Y^2)\,4T^3+(-2T^4XY+3Y^2)\,11T
\]
is $44-44=0$ and higher coefficients vanish as well.
In fact the only nonzero linearized equation is
$11\,\delta x_3-4\,\delta y_1=0$, where the subscripts indicate
coefficient indices. Thus the raw tangent space has dimension
five, and the reduced tangent space has dimension four.
The coefficient equations are nonreduced at this point.
\end{example}

\begin{corollary}\label{dim}
If $\mathcal C$ is a component of $S_n$, then
$n\ge m+\dim\mathcal C-2$. In particular $n\ge m+1$.
\end{corollary}
\begin{proof}
Choose the label with $L=M-mD$ on this component.
For a negative label use its index $j$, and for a nonnegative
label put $j=0$. Write $\ell=\ell_j$, $a=L-m\ell$,
$b=e+m\ell$. Both $a,b$ are nonnegative and
$a+b=L+e=\dim\mathcal C-2\ge1$.
Starting from $(m\ell,-m\ell)$ in the formula for $\Phi_r$,
the $r$th contribution increases by $b$ and a contribution
at distance $D$ increases by at least $a$. Hence
\[
 n\ge mH_{r,j}+a+b,\qquad
 H_{r,j}=-\ell+\sum_{i\ne r}\max(-\ell,\ell+w_{ir}).
\]
At the original convergent $(p_j,q_j)$ the residual at $r$ has
degree $-\ell_{j+1}$ and each other degree is bounded by the
corresponding maximum in this sum. By irreducibility,
\[
 0\le\deg_S F(S;p_j,q_j)\le H_{r,j}-(\ell_{j+1}-\ell_j).
\]
Thus $H_{r,j}\ge1$, proving the claim.
\end{proof}

This estimate keeps track of the dimension as well as the degree.
For the sharper absolute lower bound $m+d-1$ see the companion
treatment of small values \cite{Low}. Minimization alone can
also be read off from Theorem~\ref{spectrum}. By monotonicity it
suffices to retain $(W_j,1-W_j)$ and $(W_j+1,-W_j)$ for $j\ge0$,
using $W_0=0$ for the nonnegative list. Both are available since
$W_{j+1}-W_j\ge2$. The bound \eqref{bound} truncates this search
once any upper bound for the minimum is known. For the classification
of minimizing families see \cite{Min}.

\section{Uniform finite data and gaps}
Define $a_r=\max(0,-\min_{i\ne r}w_{ir})$,
$A=\min_r(s_r+(d-1)a_r)$, $K_0=(d-1)(d-2)$.
Let $g(m)$ count missing nonnegative integers and $c(m)$ be
the least nonnegative integer from which no degree is missing.

\begin{theorem}\label{tail}
All integers $n\ge mA+K_0$ occur. For a fixed form use the
labeled matrix of the $w_{ir}$. To decide membership below this
bound uniformly for $m\ge2$ it suffices to use, on branch $r$,
the denominator degrees for the negative rectangles with
\[
 (d-2)\ell_j\le A-s_r+(K_0-2)/2
\]
and the first degree beyond that cutoff. The latter closes the last
interval or certifies that there is no relevant negative rectangle.
No partial quotient coefficients are needed.
Both $g(m)$ and $c(m)$ are eventually affine functions on each
residue class modulo a common positive integer.
\end{theorem}
\begin{proof}
For $L\ge ma_r+d-2$ use $0\le e\le L-ma_r$.
These values fill the integer interval
$[ms_r+(d-1)L,ms_r+dL-ma_r]$. Successive intervals meet or are
adjacent. Taking the best branch proves the tail. Below it,
\eqref{bound} and $L\ge m\ell_j$ give
$m(d-2)\ell_j\le m(A-s_r)+K_0-2$. Use $K_0\ge2$ and $m\ge2$. The same
bounds decide each finite test by enumeration, since also $e\ge1-L$.
Computing the input data from series presupposes exact coefficients
and zero tests.

We give the integer elimination argument behind the last assertion,
an application of ordinary Presburger arithmetic. See
\cite[Theorem 1.10]{Woods} for counting and
\cite[Theorem 1.15 and Corollary 1.16, Property 3a]{BGW}
for the general parametric setting including maximization. Gaps are
defined by $m\ge2$, $0\le n<mA+K_0$ and failure of a finite
disjunction of existence tests for $L,e$. All tests use linear
inequalities with fixed integer coefficients after splitting the maxima.
A Boolean combination of inequalities and congruences stays of this
form after eliminating one existential integer variable $x$. Put it
in disjunctive normal form, split negated congruences into other
residues and fix $x$ modulo a common multiple of all moduli. Writing
$x=M y+t$ leaves upper or lower bounds on $y$ obtained by rounding
affine rational functions. Split the other variables into residues
modulo common denominators so that rounding is affine on each class.
Existence is comparison of every lower with every upper bound,
vacuous on a missing side. Clear denominators.

Consequently on each fixed pair of residue classes of $m,n$, gaps
are given by a finite union of intervals in $n$ with rounded affine
endpoints in $m$, restricted to the prescribed progression. Refine
the classes of $m$ once more to align endpoints with the progression.
Discard empty intervals. On a progression of step $q$ the next
interval meets or adjoins the preceding one when its first term
is at most the preceding last term plus $q$. These comparisons
stabilize by affinity.
Merging intervals within each progression gives an eventually affine
count and, when nonempty, an eventually affine last gap on each
class. Sum the counts and take one plus the largest last gap, using
$0$ for the conductor when there are no gaps.
\end{proof}

\begin{corollary}\label{windows}
Fix $F$ and integers $p\ge0$ and $q$. For all $m\ge2$ and
$0\le n\le pm+q$, the component vectors and dimensions are
determined by the weights and, on each branch, the denominator
degrees satisfying
\[
 (d-2)\ell_j\le p-s_r+\max\{0,(q-1)/2\}
\]
together with the first degree beyond this cutoff.
At $n=pm+q$ the number of components is eventually affine on each
residue class modulo a positive integer. Count an empty locus as zero.
\end{corollary}
\begin{proof}
For a negative label, \eqref{bound} gives
$m(d-2)\ell_j\le m(p-s_r)+q-1$, which proves the cutoff.
For the count, an all-equal vector contributes exactly one if
$d\mid n$ and $n\ge dmD$, and zero otherwise.
For each other vector its nearest set $I$ is a nonempty proper
subset of the roots. Choose $r=\min I$ in the fixed numbering,
put $k=|I|$ and $\sigma=\sum_{i\notin I}w_{ir}$. Necessarily
\[
       k e=pm+q-(d-k)L-m\sigma .
\]
Conversely impose this equation, one of the two lists of
Theorem~\ref{spectrum}, and the tests
$L+mw_{ir}\le e$ for $i\in I\setminus\{r\}$ and
$L+mw_{ir}>e$ for $i\notin I$. The deleted corners in both lists
are handled by $L+e\ge1$. This counts each vector once, since
$L=M-mD$ is determined and each nearest branch gives an
admissible label for the same pair.

For fixed $I$ and a fixed rectangle or the nonnegative list,
substitute for $e$. The tests now give an interval of integers $L$
and one linear congruence modulo $k$. Inequalities independent of $L$
stabilize for large $m$.
The interval is bounded by \eqref{bound} and $L\ge0$. Fixing $m$ modulo $k$ fixes the allowed
residues of $L$. On a further finite refinement of the classes of
$m$, each endpoint rounded to any one allowed progression is the
maximum or minimum of finitely many affine functions. The order
of those functions stabilizes. Each progression therefore contributes
an eventually affine count, including zero for an empty interval.
There are only finitely many choices by the cutoff.
\end{proof}

The prefix in Corollary~\ref{windows} may depend on $p,q$.
In particular the shorter prefix of Theorem~\ref{tail} need not
determine component counts over the whole spectrum.

\section{Examples and boundary cases}
\begin{example}[A limitation of the numerical prefix]\label{prefix}
Compare $X(X-SY)(X-bSY)+Y^3$ for $b=-1,3$. A rational root
would have to be a nonzero constant, impossible by the $S^2$ term.
At each center $a=0,S,bS$ the displacement $\delta$ has degree
$-2$ by simple lifting. Thus $s_r=A=2$, all off-diagonal weights
are one, and $\ell_1=2$. The cutoff of Theorem~\ref{tail} is zero, so the data read on
each branch are exactly $\ell_0=0,\ell_1=2$ in addition to the
weights. In particular the two numerical spectra agree for every
$m$. But with
$f$ the dehomogenized polynomial,
\[
 1/\delta=-f'(a)-(3a-(1+b)S)\delta-\delta^2.
\]
The fractional part has degree $-4$ for $b=-1,a=0$ and $-1$
otherwise, so $\ell_2$ is six in that case and three elsewhere.
At $n=5m+1$ the all-equal vector, if present, is the same for
both forms and has dimension at least $m+2$. For any other vector
there is exactly one nearest branch and
\[
 e=3m+1-2L,\qquad 1\le L+e=3m+1-L.
\]
Hence $L\le3m$. For $L<3m$ the negative rectangles agree
wherever they are tested, since $W_1=2m$ and $W_2\ge3m$.
The nonnegative lists agree as well. At $L=3m$ we have
$e=1-3m$. This is admissible for $\ell_2=3$ and is below the
allowed range for $\ell_2=6$. Each admissible branch gives a
distinct component of dimension three. Since $L+e>1$ for
$L<3m$, all other components have larger dimension. The forms with
$b=-1,3$ have respectively two and three components of dimension
three and their total counts differ by exactly one.
This comparison uses one degree for each $m$. It makes no assertion
about infinitely many discrepancies for a fixed $m$.
\end{example}

\begin{example}[A quartic from a Thue inequality]\label{quartic}
Fuchs and Jadrijevi\'c \cite[Theorem 1]{FJ} treat degrees up to $m$
for the quartic
\[
 (X^2+Y^2)^2+SXY(-4X^2+6XY+4Y^2).
\]
Their nonconstant solutions in that range have a nonconstant common
factor, and constant pairs descend. The range is therefore already
excluded by their theorem. The companion calculation in \cite{Low}
for nonconstant primitive pairs allows the old pair $(4P-3/2,1)$.
Its value has leading term $84P^2$ as a polynomial in $P$,
so at $m=2$ it gives degree four. After excluding descent we get
\[
 \mathcal D_2=[5,\infty)\cap\Z,\qquad
 \mathcal D_m=\{m+3,m+4\}\cup([m+6,\infty)\cap\Z)\quad(m\ge3).
\]
Indeed the dehomogenization is primitive linear in $S$ and hence
irreducible. Three branches tend to the simple zeros $0,2,-1/2$
of the coefficient of $S$, and the last is $4S+O(1)$ by the root
sum. For a bounded branch and $e\ge0$ the degree is
$e+2\max(e,L)+\max(e,L+m)$. The range $0\le e\le L$, $L\ge1$,
gives $m+[3L,4L]$ in integers. For $L\le e\le L+m$ one gets
$m+L+3e$, which for $e=1$ yields only $m+3,m+4$ and for $e\ge2$
is at least $m+6$. Above this range the degree is at least $4m$.
The intervals $[3L,4L]$ for $L\ge2$ meet or adjoin from $6$ onwards.
The last branch gives $e+3\max(e,L+m)\ge3m+1$.
Negative rectangles also start at least at $3m+1$ by
\eqref{bound} and $L\ge m$. When $m=2$ the last branch at
$(L,e)=(0,1)$ fills degree seven, as required.
\end{example}

\begin{example}[Several denominator degrees in one component]
Take $F=\prod_{i=0}^5(X-iSY)+Y^6$ and $m=2$. Any proper monic
factor of positive degree in $\C[S][z]$ takes constant unit values
at $iS$, all equal by reduction modulo $S$. Subtracting this constant
contradicts its degree, proving irreducibility by Gauss's lemma.
At each center put $z=iS+S^{-5}u$. The limiting equation is linear
with nonzero slope and nonzero root, so successive coefficients lift
uniquely. Thus $w_{ir}=1$ off the diagonal and $\ell_1=5$ at every
branch. Negative rectangles start at degree at least $51$ by
\eqref{bound}. For $L=0,1$ the nonnegative list yields respectively
$11,12,18$ and $15,\ldots,18$ up to $19$, since $e>L+2$ gives $6e$.
At $18$ both $L=0$ and $L=1$ give the constant vector $(3,\ldots,3)$
and hence a single component of dimension six by Theorem~\ref{components}.
For $L\ge2$ the intervals $[10+5L,12+6L]$ fill the tail from $20$.
Hence the spectrum is exactly
$\{11,12,15,16,17,18\}\cup([20,\infty)\cap\Z)$.
The sufficient tail bound $30$ need not be the conductor.
\end{example}

\begin{example}[A negative-error tie and a nonconstant quotient]\label{tie}
Put $G(X,Z)=X^3-S^2XZ^2+Z^3$ and $F(X,Y)=G(X,S^2X+Y)$.
This is monic. The original cubic has no rational root, as a root
would have to be a nonzero constant, and the change is invertible.
Writing $z=Su$ gives three simple limiting roots of $u^3-u+S^{-3}$.
The original roots are $\gamma_\pm=\pm S+O(S^{-2})$ and
$\deg\gamma_0=-2$. For $\beta_i=\gamma_i/(1-S^2\gamma_i)$
the denominator degrees are $3,3,-6$ since $1-S^2\gamma_i=-\gamma_i^3$.
Thus $w_{-+}=-5$, $w_{0+}=4$. From
$\beta_+^{-1}=-S^2+1/\gamma_+$ and
$1/(\gamma_+-S)=-\gamma_+(\gamma_++S)$ the first partial quotients
are $0,-S^2,S,-2S^2$. Take $P=2T^2$ and $j=2$, so
$V_1=(1,-P^2)^t$, $V_2=(P,1-P^3)^t$, $W_2=6$, $W_3=10$.
At $(L,e)=(6,-4)$ take $K=P+T$, $C=c$. The quotient is $1$, giving
\[
 X=cP+T,\qquad Y=c-1-P^2X,\qquad
 F(P;X,Y)=X(X^2-P^2(c-1)^2)+(c-1)^3 .
\]
At $c=0$ the denominator degree drops, at $c=1$ primitivity fails,
and at $c=1/2$ the pair remains new and primitive but the degree
drops from $6$ to $5$. Indeed the minus residual has numerator
$X-\gamma_-(P)(c-1)=T+O(T^{-4})$ over $1-P^2\gamma_-(P)$.
At $c=2$ all three failures are avoided. Replacing $K$ by $P$ at
$c=2$ gives an old pair with the same degrees.

For the same $P,j,L$ take instead $K=T^3$, $C=2$.
Now $Q(K)=T/2$. Taking $A=C$ would give $Y$ of degree seven.
The corrected $A=2-T/2$ gives
\[
 X=2P,\qquad Y=2-T/2-P^2X.
\]
These are coprime since $Y(0)=2$, and $Y$ is outside $\C[P]$.
For either sign the numerator $X-\gamma_\pm(P)(2-T/2)$ has
degree three and the denominator $1-P^2\gamma_\pm(P)$ has degree
six. The residual vector in the order $(+,-,0)$ is $(-3,-3,14)$.
Here $s_+=-1$ and $\lambda=7$, while the degree is eight,
as predicted by \eqref{conversion}.
\end{example}

\paragraph{Use of AI tools.}
The manuscript was primarily generated and prepared with AI assistance.
Independent human verification of the mathematical arguments is not claimed.

\end{document}